\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,tikz}
\usepackage[title]{appendix}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,
  pdfauthor={Peter Graham},
  pdftitle={Disproof of the Graham--Lubachevsky tightness conjecture for disk packings in triangles}]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem*{openquestion}{Open questions}

\title{Disproof of the Graham--Lubachevsky tightness conjecture for disk packings in triangles}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{December 28, 2026}

\begin{document}
\maketitle

\begin{abstract}
In 1995 Graham and Lubachevsky predicted that adding one disk to a full triangular packing of unit-diameter disks forces the side of the smallest enclosing equilateral triangle to grow by at least a fixed positive amount. We disprove this prediction, made an explicit conjecture by Chung and Graham in 2009, and verify both our theorems in Lean.
For $T(m)=m(m+1)/2$ disks in $m$ rows, the increase in side length needed to fit $c(m)$ more disks with rearrangement tends to zero as $m$ grows if and only if $c(m)/m\to0$.
Explicit packings, checked in exact integer arithmetic, improve on those that Graham and Lubachevsky conjectured to be optimal for $T(2k)+1$ and $T(2k+1)+1$ disks when $k\ge734$, and for $T(3k+1)+2$ disks when $k\ge759$.
We raise alternate blocks of disks to widen a narrow gap in stages until a zigzag chain fits one extra disk.

This work has not yet been reviewed by experts. The proofs, Lean formalization, computations, code and text were produced by AI models from OpenAI, Anthropic and Google, working under the author's direction.
\end{abstract}

\section{Introduction}

How large must an equilateral triangle be to hold $n$ nonoverlapping equal disks?
Two unit-diameter disks have disjoint interiors exactly when their centers are at least $1$ apart. A disk fits exactly when its center lies at least $1/2$ inside each wall. Moving the walls inward by $1/2$ reduces the inradius by $1/2$. Since the inradius is one third of the altitude, the enclosing side exceeds the side of the triangle of centers by the constant $\sqrt3$. We measure the inner side. Let $L(n)$ be the least side of an equilateral triangle that contains $n$ points at mutual distances at least $1$, with $L(1)=0$.
Write $T(j)=j(j+1)/2$. The triangular lattice gives $L(T(m))\le m-1$, and Oler~\cite{Oler} proved equality in 1961.
Oler also asked, following a conversation with Erd\H os, how much the side must grow for one more point, and noted that the inequality gives only a weak estimate.

Suppose that a fixed number $c$ of disks is added and all may be rearranged. Graham and Lubachevsky~\cite[Section~6]{GL} believed that the cost $L(T(m)+c)-(m-1)$ stays above a positive constant, and called the full triangles ``tight''. For $c=1$ Chung and Graham~\cite[Section~5]{CG} explicitly conjectured a positive lower bound independent of $m$. We disprove this for every fixed $c$.
The Erd\H os--Oler conjecture that $L(T(m)-1)=L(T(m))$ for $m\ge2$ is a separate question~\cite{Oler}.

\begin{theorem}\label{thm:tight}
Let $c(m)\ge1$ be integers. Then $L(T(m)+c(m))-(m-1)\to0$ as $m\to\infty$ if and only if $c(m)/m\to0$.
\end{theorem}

The construction gives a uniform bound: for every $\varepsilon>0$ there is a number $C$, depending only on $\varepsilon$, such that any $c\ge1$ disks can be added at cost at most $\varepsilon$ whenever $m\ge Cc$.

Graham and Lubachevsky~\cite[Section~5]{GL} used simulations to propose packings for seven infinite families. Three add disks to a triangle of $T(m)$ disks, giving $T(2k)+1$, $T(2k+1)+1$ and $T(3k+1)+2$. In each case the proposed side exceeds $m-1$ by more than $\frac2{\sqrt3}-1=0.1547\dots$ (Section~\ref{sec:sides}). Thus Theorem~\ref{thm:tight} rules out optimality for all sufficiently large $k$.
\begin{theorem}\label{thm:explicit}
The packings conjectured in~\cite{GL} are not optimal for $n=T(2k)+1$ and $n=T(2k+1)+1$ with any $k\ge734$, and for $n=T(3k+1)+2$ with any $k\ge759$.
\end{theorem}

At the small end of these families, Melissen~\cite{M1,M2} proved optimality for $n=4$, $7$, $11$ and $12$. For $n=4$ Milano had done so before (see~\cite{MS}).
In 2026 Moki and Julio~\cite{MJ} enclosed the optimum for $n=16$ in a narrow interval. For this size seshat1789~\cite{Se} announced optimality of both arrangements of Melissen and Schuur~\cite{MS}, and also announced optimality for $n=17$ and local optimality for $n=22$.
Hernandez~\cite{H1,H2} announced, in two preprints reviewed by AI, that the best packings of~\cite{GL} are optimal for $22\le n\le26$ and $29\le n\le31$.
Amore's numerical search~\cite{Amore,AmoreC} covers sizes up to $n=400$.

The ranges of Theorem~\ref{thm:explicit} begin at $1\,078\,247$, $1\,079\,716$ and $2\,595\,783$ disks. Proposition~\ref{prop:single} treats one smaller case, $k=720$ for $T(2k)+1$, with $1\,037\,521$ disks.
We give no other explicit counterexample below these thresholds. We do not treat the four other families in~\cite{GL}, with $T(k+2)-2$, $T(2k+3)-3$, $4T(k)$ and $2T(k+1)+2T(k)-1$ disks.

Section~\ref{sec:upper} and Appendix~\ref{app:layers} describe the explicit packings for Theorem~\ref{thm:explicit} and their integer checks. Section~\ref{sec:verify} describes the Lean proofs of both theorems.

\section{Overview}\label{sec:overview}

In the 1995 pattern for $T(2k)+1$, the top $2k-1$ rows are part of a lattice, lifted slightly off the floor. The bottom row holds $2k+1$ disks instead of $2k$: every second disk rises until it touches the row above, so that its neighbors can move closer together.
If the side is $2k-1+s$, the $2k$ horizontal spacings must shrink by $1-s$ in total.
Near the middle the raised disks lie almost directly below lattice disks, leaving little room to rise or to shorten the spacings.

We apply the same ripple to $R$ rows at once, using upright and inverted triangular blocks in turn, each with $T(R)$ disks, as in the strip packings of Moln\'ar~\cite[Example~1.1]{Furedi}. For Theorem~\ref{thm:explicit} we start with one extra disk in each row, so each row must shorten by nearly a unit. Raising the inverted blocks accounts for most of this shortening. We stop the ripples from the two corners just before the bottleneck and lay the rows flat. The two flat parts are still too close together. A finite \emph{core} joins them, with a few disks fewer than the lattice would have there (Figure~\ref{fig:core}). If fewer than $R$ disks are missing, the layer still gains. Explicit cores give the required gains.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.78,xtl/.style={gray!70,fill=gray!15},flt/.style={black,fill=white},cor/.style={black,fill=blue!18}]
\clip (-1.2,-.52) rectangle (17.1,3.3);
\draw[xtl] (0.583,2.742) circle (.5);
\draw[xtl] (1.583,2.742) circle (.5);
\draw[xtl] (2.583,2.742) circle (.5);
\draw[xtl] (3.583,2.742) circle (.5);
\draw[xtl] (4.583,2.742) circle (.5);
\draw[xtl] (5.583,2.742) circle (.5);
\draw[xtl] (6.583,2.742) circle (.5);
\draw[xtl] (7.583,2.742) circle (.5);
\draw[xtl] (8.583,2.742) circle (.5);
\draw[xtl] (9.583,2.742) circle (.5);
\draw[xtl] (10.583,2.742) circle (.5);
\draw[xtl] (11.583,2.742) circle (.5);
\draw[xtl] (12.583,2.742) circle (.5);
\draw[xtl] (13.583,2.742) circle (.5);
\draw[xtl] (14.583,2.742) circle (.5);
\draw[xtl] (15.583,2.742) circle (.5);
\draw[xtl] (16.583,2.742) circle (.5);
\draw[xtl] (17.583,2.742) circle (.5);
\draw[flt] (-0.345,0.000) circle (.5);
\draw[flt] (0.655,0.000) circle (.5);
\draw[flt] (1.655,0.000) circle (.5);
\draw[flt] (12.511,0.000) circle (.5);
\draw[flt] (13.511,0.000) circle (.5);
\draw[flt] (14.511,0.000) circle (.5);
\draw[flt] (0.155,0.866) circle (.5);
\draw[flt] (1.155,0.866) circle (.5);
\draw[flt] (2.155,0.866) circle (.5);
\draw[flt] (13.011,0.866) circle (.5);
\draw[flt] (14.011,0.866) circle (.5);
\draw[flt] (15.011,0.866) circle (.5);
\draw[flt] (0.655,1.732) circle (.5);
\draw[flt] (1.655,1.732) circle (.5);
\draw[flt] (2.655,1.732) circle (.5);
\draw[flt] (13.511,1.732) circle (.5);
\draw[flt] (14.511,1.732) circle (.5);
\draw[flt] (15.511,1.732) circle (.5);
\draw[cor] (2.655,0.000) circle (.5);
\draw[cor] (4.583,0.371) circle (.5);
\draw[cor] (3.655,0.000) circle (.5);
\draw[cor] (5.512,0.000) circle (.5);
\draw[cor] (6.512,0.000) circle (.5);
\draw[cor] (7.512,0.001) circle (.5);
\draw[cor] (8.512,0.002) circle (.5);
\draw[cor] (9.512,0.000) circle (.5);
\draw[cor] (10.512,0.004) circle (.5);
\draw[cor] (11.008,0.875) circle (.5);
\draw[cor] (3.158,0.868) circle (.5);
\draw[cor] (6.510,1.744) circle (.5);
\draw[cor] (6.001,0.872) circle (.5);
\draw[cor] (7.001,0.873) circle (.5);
\draw[cor] (8.003,0.873) circle (.5);
\draw[cor] (9.510,1.744) circle (.5);
\draw[cor] (10.004,0.874) circle (.5);
\draw[cor] (11.512,0.009) circle (.5);
\draw[cor] (12.010,0.876) circle (.5);
\draw[cor] (3.654,1.744) circle (.5);
\draw[cor] (4.582,1.371) circle (.5);
\draw[cor] (5.510,1.744) circle (.5);
\draw[cor] (7.510,1.744) circle (.5);
\draw[cor] (8.510,1.744) circle (.5);
\draw[cor] (10.510,1.742) circle (.5);
\draw[cor] (11.510,1.742) circle (.5);
\draw[cor] (9.003,0.874) circle (.5);
\draw[cor] (12.510,1.744) circle (.5);
\draw (-2,-.5)--(18,-.5);
\end{tikzpicture}
\caption{Schematic core for three rows under a lifted lattice (gray). The rows lie flat on both sides (white). The core (blue) bridges the shortened gap with two fewer disks.}
\label{fig:core}
\end{figure}

For Theorem~\ref{thm:tight} we start with just $T(m)$ disks and a small lift $\varepsilon$. With no extra disks yet, even short ripples pull the flat parts toward opposite corners, opening a slit of width proportional to $\varepsilon$ along a lattice line.
A wide slit holds an extra disk in a zigzag chain, but this one is narrow. We ripple a block of many rows inside it. At the bottleneck a new slit runs across the first along a lattice line tilted by $60^\circ$ or $120^\circ$. Its width is at least $1.4$ times the original width. After finitely many steps a chain fits. For fixed $\varepsilon$ this adds one disk in a bounded region, so $c$ copies fit along a slit of length proportional to $c$.

Appendices~\ref{app:proofs}--\ref{app:layers} give the deferred proofs.

\section{Adding a small number of disks}\label{sec:tight}

Points are complex numbers. Let $H=\frac{\sqrt3}2$, $\omega=\frac12+iH$ and $\Lambda=\mathbb Z+\mathbb Z\omega$. Row $r$ of $\Lambda$ consists of the sites $j+r\omega$ with $j\in\mathbb Z$.
Let $v$ have period $1$ with
\[
  v(u)=\sqrt{1-(\tfrac12-|u|)^2}-H\qquad(|u|\le\tfrac12).
\]
A site of row $r+1$ moved by $u+iz$, with $z\ge0$, has distance at least $1$ from all sites of row $r$ and lower rows exactly when $z\ge v(u)$.
On $[0,\frac12]$ the function $v$ is concave with $v(0)=0$ and right derivative $v'_+(0)=\frac1{\sqrt3}$. Hence
\begin{equation}\label{eq:v}
  0\le v\le 1-H<0.134,\qquad v(u)\le\tfrac{|u|}{\sqrt3},\qquad |v(u)-v(u')|\le\tfrac{|u-u'|}{\sqrt3}.
\end{equation}

\subsection{Rippled blocks}

A \emph{piece} is a set of sites that are all moved by the same complex number, its \emph{shift}.

\begin{lemma}\label{lem:edge}
Let $0\le\eta<\frac14$, $|e|\le\frac12$ and $(1-\eta)^2+e^2\ge1$. Let $X$ and $Y$ be pieces with shifts $s$ and $s-\eta+ie$. All distances between $X$ and $Y$ are at least $1$ in each of the following cases, for an integer $k$.
\begin{enumerate}
\item[\textup{(a)}] $e\ge0$, the sites $j+r\omega$ of $X$ have $j+r\le k$, and those of $Y$ have $j+r\ge k+1$.
\item[\textup{(b)}] $e\le0$, the sites of $X$ have $j\le k$, and those of $Y$ have $j\ge k+1$.
\end{enumerate}
\end{lemma}

Cut the rows $0\le r<K$ into upright and inverted triangles with $K$ sites on each side,
\begin{align*}
  A_i&=\{j\ge i(K+1),\ j+r\le i(K+1)+K-1\},\\
  B_i&=\{j+r\ge i(K+1)+K,\ j\le i(K+1)+K\},
\end{align*}
in the order $\dots,A_0,B_0,A_1,B_1,\dots$.
Neighbors are separated as in Lemma~\ref{lem:edge}, with case (a) from $A_i$ to $B_i$ and case (b) from $B_i$ to $A_{i+1}$.
The real parts of the sites of two triangles that are $l\ge2$ places apart differ by at least $l$. If each shift is obtained from the previous one by a step $-\eta+ie$ with $\eta<\frac14$, the triangles stay at distance at least $\frac34l>1$.
All this remains true if a triangle at the end of the sequence is replaced by a longer piece with the same facing edge.

\subsection{Slits}

Let $o=\tau+iP$ with $P>0$, and let $K\ge1$. Leave the rows $r<0$ of $\Lambda$ in place and move the rows $r\ge K$ by $o$. The $K$ intervening rows form a \emph{slit} with \emph{opening} $o$. Its \emph{width} $P$ is the extra vertical separation created by the shift. We call $o$ \emph{solvable} if for some $K$ one can replace finitely many sites in these rows by one more point than we remove, so that all distances are at least $1$ and all other sites of these rows stay in place.
If this is possible for some $K$, it is possible for all larger $K$.
A slit along a lattice line at $60^\circ$ or $120^\circ$ becomes one of this form by a rotation that preserves $\Lambda$.

A piece in the $K$ rows with shift $u+iz$ has distance at least $1$ from both outer parts if $v(u)\le z\le P-v(u-\tau)$. Let
\[
  G(u)=P-v(u)-v(u-\tau),
\]
the upper end of this interval minus the lower. If $G(u)\ge0$, the ends are called the low and the high position at $u$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.72,xtl/.style={gray!70,fill=gray!15},flt/.style={black,fill=white},cor/.style={black,fill=blue!18}]
\clip (-2.3,-.9) rectangle (17.3,1.5);
\draw[xtl] (-2.500,-0.866) circle (.5);
\draw[xtl] (-2.500,1.486) circle (.5);
\draw[xtl] (-1.500,-0.866) circle (.5);
\draw[xtl] (-1.500,1.486) circle (.5);
\draw[xtl] (-0.500,-0.866) circle (.5);
\draw[xtl] (-0.500,1.486) circle (.5);
\draw[xtl] (0.500,-0.866) circle (.5);
\draw[xtl] (0.500,1.486) circle (.5);
\draw[xtl] (1.500,-0.866) circle (.5);
\draw[xtl] (1.500,1.486) circle (.5);
\draw[xtl] (2.500,-0.866) circle (.5);
\draw[xtl] (2.500,1.486) circle (.5);
\draw[xtl] (3.500,-0.866) circle (.5);
\draw[xtl] (3.500,1.486) circle (.5);
\draw[xtl] (4.500,-0.866) circle (.5);
\draw[xtl] (4.500,1.486) circle (.5);
\draw[xtl] (5.500,-0.866) circle (.5);
\draw[xtl] (5.500,1.486) circle (.5);
\draw[xtl] (6.500,-0.866) circle (.5);
\draw[xtl] (6.500,1.486) circle (.5);
\draw[xtl] (7.500,-0.866) circle (.5);
\draw[xtl] (7.500,1.486) circle (.5);
\draw[xtl] (8.500,-0.866) circle (.5);
\draw[xtl] (8.500,1.486) circle (.5);
\draw[xtl] (9.500,-0.866) circle (.5);
\draw[xtl] (9.500,1.486) circle (.5);
\draw[xtl] (10.500,-0.866) circle (.5);
\draw[xtl] (10.500,1.486) circle (.5);
\draw[xtl] (11.500,-0.866) circle (.5);
\draw[xtl] (11.500,1.486) circle (.5);
\draw[xtl] (12.500,-0.866) circle (.5);
\draw[xtl] (12.500,1.486) circle (.5);
\draw[xtl] (13.500,-0.866) circle (.5);
\draw[xtl] (13.500,1.486) circle (.5);
\draw[xtl] (14.500,-0.866) circle (.5);
\draw[xtl] (14.500,1.486) circle (.5);
\draw[xtl] (15.500,-0.866) circle (.5);
\draw[xtl] (15.500,1.486) circle (.5);
\draw[xtl] (16.500,-0.866) circle (.5);
\draw[xtl] (16.500,1.486) circle (.5);
\draw[xtl] (17.500,-0.866) circle (.5);
\draw[xtl] (17.500,1.486) circle (.5);
\draw[flt] (-2.000,0.000) circle (.5);
\draw[flt] (-1.000,0.000) circle (.5);
\draw[flt] (16.000,0.000) circle (.5);
\draw[flt] (17.000,0.000) circle (.5);
\draw[cor] (0.000,0.000) circle (.5);
\draw[cor] (0.938,0.587) circle (.5);
\draw[cor] (1.875,0.061) circle (.5);
\draw[cor] (2.812,0.536) circle (.5);
\draw[cor] (3.750,0.102) circle (.5);
\draw[cor] (4.688,0.504) circle (.5);
\draw[cor] (5.625,0.126) circle (.5);
\draw[cor] (6.562,0.488) circle (.5);
\draw[cor] (7.500,0.134) circle (.5);
\draw[cor] (8.438,0.488) circle (.5);
\draw[cor] (9.375,0.126) circle (.5);
\draw[cor] (10.312,0.504) circle (.5);
\draw[cor] (11.250,0.102) circle (.5);
\draw[cor] (12.188,0.536) circle (.5);
\draw[cor] (13.125,0.061) circle (.5);
\draw[cor] (14.062,0.587) circle (.5);
\draw[cor] (15.000,0.000) circle (.5);
\end{tikzpicture}
\caption{The chain of Lemma~\ref{lem:chain} in a slit with $\tau=0$ and $P=0.62$: seventeen disks (blue) in place of sixteen, at equal horizontal distances $\frac{15}{16}$.}
\label{fig:chain}
\end{figure}

\begin{lemma}\label{lem:chain}
If $G(u)>0$ for all $u$, then $o$ is solvable. In particular $o$ is solvable if $P>2(1-H)=0.2679\ldots$.
\end{lemma}

\begin{lemma}\label{lem:nest}
If $P>0$ and $|\tau|<\sqrt3P$, then $\tau+iP$ is solvable.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:chain} we may assume $P<0.27$.
Let $u_\pm=\frac12(\tau\pm\sqrt3P)$, so $u_-<0<u_+$. For $u_-<u<u_+$ we have $|u|+|u-\tau|<\sqrt3P$, and \eqref{eq:v} gives $G(u)>0$.
Let $\theta=0.95$, $u_1=\theta u_-$ and $u_2=\theta u_+$. Then $G$ has a positive minimum on $[u_1,u_2]$. We take $K$ large and fill the $K$ rows from left to right as follows.
\begin{enumerate}
\item[1.] The unchanged left end acts as an upright piece with shift $0$. Alternate inverted and upright triangles, decreasing the real part of the shift from $0$ to $u_1$ in an even number of small equal steps. Upright triangles are in the low position and inverted ones in the high position.
\item[2.] Replace the last upright triangle of step~1 by a long piece $F_1$ with shift $s_1$ in the low position at $u_1$.
\item[3.] A long piece $F_2$ replaces the first inverted triangle of step~4. Its shift $s_2$ is in the high position at $u_2$.
\item[4.] Starting with this inverted piece, alternate inverted and upright pieces as before. Decrease the real part of the shift from $u_2$ to $0$ in an odd number of small equal steps. The unchanged right end acts as the final upright piece.
\end{enumerate}
If the steps are small enough, the heights of neighbors in 1 and 4 differ by at least a fixed positive amount and by at most $P<\frac12$, so Lemma~\ref{lem:edge} applies.

Only the boundary between $F_1$ and $F_2$ remains. Let $D=s_2-s_1$. Its real part is $\theta\sqrt3P>0$.
If $\operatorname{Im}D\ge0$, let the boundary be a lattice line at $120^\circ$ and let $\rho=\omega$. Otherwise let it be a lattice line at $60^\circ$ and let $\rho=\omega^2$.
Multiplication by $\rho$ makes the boundary horizontal, with $F_1$ below and $F_2$ above. So $F_1$ and $F_2$ bound a slit with opening $\rho D$.
The argument of $D$ is in $[0^\circ,90^\circ)$ in the first case and in $(-90^\circ,0^\circ)$ in the second, so the argument of $\rho D$ is in $(30^\circ,150^\circ)$. Hence $\rho D=\tau'+iP'$ with $|\tau'|<\sqrt3P'$, and
\[
  P'=H\operatorname{Re}D+\tfrac12|\operatorname{Im}D|\ge\tfrac32\theta P>1.4P .
\]
Repeat the construction for $\rho D$. After finitely many repetitions the width exceeds $0.27$, and Lemma~\ref{lem:chain} applies. By induction $\rho D$ is solvable.

This solution removes finitely many sites and inserts finitely many points, and it does not depend on $K$. Its unchanged sites in the intervening rows carry the shift of $F_1$. Translate the solution along the boundary into the middle of the $K$ rows and take $K$ so large that all removed sites lie in the $K$ rows and all inserted points are far from the outer parts. Then choose $F_1$ and $F_2$ so long that the removed sites and the inserted points are far from the triangles in 1 and 4.
All other points between these triangles belong to $F_1$ or $F_2$. So all distances are at least $1$, and one point was added in total.
\end{proof}

\subsection{\texorpdfstring{Proof of Theorem~\ref{thm:tight}}{Proof of the main theorem}}

Let $X=L(T(m)+c)-(m-1)$, where $c=c(m)$. For $N$ noncollinear points at mutual distances at least $1$, Oler~\cite[(1)]{Oler} gives $N\le(2/\sqrt3)A+B/2+1$, where $A$ and $B$ are the area and perimeter of their convex hull. In an equilateral triangle of side $x$ we have $A\le\sqrt3 x^2/4$ and $B\le3x$, so $N\le\frac12(x+1)(x+2)$. For collinear points this follows from $N\le x+1$.
With $x=m-1+X$ this gives $c\le X(m+\frac12)+\frac12X^2$. So $X\ge0$, and if $X\le1$ then $X\ge\frac c{m+1}$. Hence $X\to0$ implies $c(m)/m\to0$.

For the converse it suffices to show that for every $\varepsilon$ with $0<\varepsilon<0.1$ there is a number $C$ such that $L(T(m)+c)\le m-1+\varepsilon$ whenever $c\ge1$ and $m\ge Cc$.

Let the triangle have corners $0$, $S$ and $S\omega$, where $S=m-1+\varepsilon$. For a large $R$, move the sites $j+r\omega$ with $R\le r\le m-1$ and $0\le j\le m-1-r$ by $\varepsilon\omega$. These rows touch both slanted sides.
The other $R$ rows form a layer. A piece of the layer with shift $u+iz$ is above the floor and at distance at least $1$ from the rows above if $0\le z\le\varepsilon H-v(u-\frac\varepsilon2)$. By \eqref{eq:v} this interval has positive length for $-\varepsilon<u<2\varepsilon$.
Let $\theta=0.95$.
\begin{itemize}
\item In the left corner we start with an upright triangle with shift $0$. Inverted and upright triangles follow in turn, with real parts decreasing from $0$ to $-\theta\varepsilon$ in a large even number of equal steps, upright ones on the floor and inverted ones in the highest position. Heights are less than $\varepsilon H<\frac12$, so Lemma~\ref{lem:edge} applies as before. Then a long piece $F_1$ lies on the floor with shift $-\theta\varepsilon$.
\item The right corner is the mirror image. Sites in the right corner have shift $\varepsilon$, and a long piece $F_2$ lies on the floor with shift $\varepsilon+\theta\varepsilon$.
\end{itemize}
Only the first and the last upright triangle have sites on the lattice lines along the slanted sides. All other sites are at least one lattice line further in, at distance $H$. Compared with the lattice through their own corner they move by less than $2\varepsilon<H$, so they stay in the triangle.

Let a lattice line at $120^\circ$ be the boundary between $F_1$ and $F_2$. As before, they bound a slit with opening $\omega D$, where $D=(1+2\theta)\varepsilon$ is real and positive. The argument of $\omega D$ is $60^\circ$, so the slit is solvable by Lemma~\ref{lem:nest}.
This solution changes a bounded part of the slit, whose size depends only on $\varepsilon$. So there is a number $C_1$, depending only on $\varepsilon$, such that $R=\lceil C_1c\rceil$ rows have room for $c$ solutions one after another along the slit, far from each other, from the floor and from the rows above.
The packing then has $T(m)+c$ points.

The number of triangles also depends only on $\varepsilon$, and each pair takes $R+1$ sites of a row. The boundary and the solutions take at most a constant times $R$ further sites. So there is room if $m\ge Cc$ for a suitable $C$. For larger $m$ we take $F_1$ and $F_2$ longer.\qed

\section{Explicit packings for all large triangles}\label{sec:upper}

For each row of Table~\ref{tab:layers} we build one bottom layer. Inserting flat columns extends it to all larger triangles at the same cost.

Place the triangle with corners $(0,0)$, $(S,0)$ and $(S/2,S\sqrt3/2)$, where $S=m-1+\varepsilon$.
Write a point as $(x,q\sqrt3)$. It lies in the triangle exactly when $q\ge0$, $x\ge q$ and $S-x\ge q$.
Call $x-q$ its \emph{column number}. If two points differ by $(\Delta x,\Delta q\sqrt3)$ and their column numbers differ by $\Delta p=\Delta x-\Delta q$, their squared distance is
\begin{equation}\label{eq:col}
  (\Delta p+\Delta q)^2+3(\Delta q)^2=\tfrac34(\Delta p)^2+\bigl(\tfrac12\Delta p+2\Delta q\bigr)^2\ge\tfrac34(\Delta p)^2 .
\end{equation}

Fix $R\ge1$ and $0\le\varepsilon\le1$. Row $r$ of the \emph{lifted lattice}, for $R\le r\le m-1$, consists of the points
\[
  \Bigl(i+\tfrac r2+\tfrac\varepsilon2,\;(r+\varepsilon)\tfrac{\sqrt3}2\Bigr),\qquad 0\le i\le m-1-r .
\]
Their column numbers are the integers $i$. They lie in the triangle, at mutual distances at least $1$.
Let $P$ be a finite set of points in the triangle. Suppose that, for some integer $V\ge1$, $V\varepsilon$ and all $2Vx$, $2Vq$ with $(x,q\sqrt3)\in P$ are integers. This common denominator lets us check the layer by integer arithmetic. We call $P$ a \emph{layer} for $(m,R,\varepsilon)$ if
\begin{enumerate}
\item[(a)] every point of $P$ is lower than row $R$ of the lifted lattice;
\item[(b)] the points of $P$ and of rows $R$ and $R+1$ have mutual distances at least $1$;
\item[(c)] for some real $c$, $P$ contains the points $(c+i+\tfrac r2,\tfrac r2\sqrt3)$ with $0\le i\le7$ and $0\le r\le R-1$, and no other point of $P$ has a column number strictly between $c-1$ and $c+8$.
\end{enumerate}
The $8R$ points in (c) form eight flat lattice columns, with column numbers $c,\dots,c+7$.
The \emph{gain} of $P$ is $g=|P|-\sum_{r=0}^{R-1}(m-r)$, its excess over the bottom $R$ rows of $T(m)$.

\begin{lemma}\label{lem:stretch}
If a layer for $(M,R,\varepsilon)$ with gain $g\ge0$ exists, then $L(T(m)+g)\le m-1+\varepsilon$ for every $m\ge M$.
\end{lemma}

\begin{proposition}\label{prop:cert}
For every row $(M,R,\varepsilon)$ of Table~\ref{tab:layers} there is a layer for $(M,R,\varepsilon)$, with gain $1$ in the left part of the table and gain $2$ in the right part.
\end{proposition}

\begin{proof}
The layers are given by a program, with $x$ and $q$ as integer multiples of $10^{-12}$. All conditions are then statements about integers, which a second program checks exactly (Appendix~\ref{app:layers}).
\end{proof}

\begin{table}[ht]
\centering\small
\begin{tabular}[t]{@{}rrrl@{}}
\toprule
\multicolumn{4}{c}{$n=T(2k)+1$ and $T(2k+1)+1$}\\
$k$ & $M$ & $R$ & $\varepsilon$\\
\midrule
$734$--$736$ & $1468$ & $9$ & $0.1781$\\
$737$--$739$ & $1474$ & $11$ & $0.17803$\\
$740$--$745$ & $1480$ & $9$ & $0.17791$\\
$746$--$754$ & $1492$ & $9$ & $0.17773$\\
$755$--$775$ & $1510$ & $11$ & $0.17734$\\
$776$--$812$ & $1552$ & $11$ & $0.17667$\\
$813$--$889$ & $1626$ & $11$ & $0.17541$\\
$890$--$1080$ & $1780$ & $11$ & $0.17296$\\
$1081$--$1729$ & $2162$ & $11$ & $0.16814$\\
$1730$--$11005$ & $3460$ & $11$ & $0.15866$\\
$\ge5450$ & $10900$ & $5$ & $0.1545$\\
\bottomrule
\end{tabular}\qquad\qquad
\begin{tabular}[t]{@{}rrrl@{}}
\toprule
\multicolumn{4}{c}{$n=T(3k+1)+2$}\\
$k$ & $M$ & $R$ & $\varepsilon$\\
\midrule
$759$--$762$ & $2278$ & $11$ & $0.17758$\\
$763$--$769$ & $2290$ & $11$ & $0.17745$\\
$770$--$775$ & $2311$ & $11$ & $0.17733$\\
$776$--$789$ & $2329$ & $11$ & $0.17707$\\
$790$--$809$ & $2371$ & $11$ & $0.17671$\\
$810$--$845$ & $2431$ & $11$ & $0.17611$\\
$846$--$910$ & $2539$ & $11$ & $0.1751$\\
$911$--$1045$ & $2734$ & $11$ & $0.17336$\\
$1046$--$1347$ & $3139$ & $11$ & $0.17052$\\
$1348$--$2328$ & $4045$ & $11$ & $0.16576$\\
$2329$--$15238$ & $6988$ & $11$ & $0.15789$\\
$\ge5667$ & $17000$ & $8$ & $0.1545$\\
\bottomrule
\end{tabular}
\caption{Layers for Theorem~\ref{thm:explicit}. Each works throughout its indicated range of $k$. Ranges overlap.}
\label{tab:layers}
\end{table}

\section{The sides of the 1995 patterns}\label{sec:sides}

Write the side of the triangle of centers as $m-1+s$ and call $s$ the \emph{excess in side length}. By Oler's theorem $s\ge0$.

\subsection{\texorpdfstring{The patterns for $T(2k)+1$ and $T(3k+1)+2$}{The patterns for T(2k)+1 and T(3k+1)+2}}\label{sec:pq}

These patterns belong to the two-parameter family of Graham and Lubachevsky~\cite[(3)]{GL}. A lift of $s$ rows means the translation $(s/2,s\sqrt3/2)$ of Section~\ref{sec:upper} with $\varepsilon=s$.
Let $p,q\ge1$ and $m=(p+1)(q+1)-2$. The top $m-q$ rows form a triangle of the lattice, lifted by $s$ rows, which touches both slanted sides.
Below it stand $p+1$ upright triangles $T(q)$ on the floor, the first and the last in the corners. Between them are $p$ inverted triangles $T(q)$, each touching the lattice. In each common row the facing disks of neighboring triangles touch.
There are $T(m)+q$ disks.
The patterns for $T(2k)+1$ and $T(3k+1)+2$ have $(p,q)=(k,1)$ and $(k,2)$.

We read the contacts from the marked tangencies in~\cite[Figures~5.4 and~5.12]{GL} for $q=1$ and $2$, respectively. Each repeat adds one inverted and one upright triangle. The $q$ top disks of the inverted triangle touch consecutive lattice disks, followed by one loose disk between repeats. Number the rows from $0$ upwards and the disks of each row from $0$, from left to right. The top row of inverted triangle $i$, for $0\le i\le p-1$, consists of the disks $i(q+1)+j$ of row $q-1$ with $1\le j\le q$. Each of them touches disk $i(q+1)+j-1$ of row $q$, above it. The leftmost top disk of inverted triangle $i$ is on or to the right of the directed line from its left neighbor, disk $i(q+1)$ of row $q-1$, to disk $i(q+1)$ of row $q$.
The other $p-1$ disks of row $q$ are loose in~\cite{GL}, meaning they have room to move. We use none of their contacts.

\begin{proposition}\label{prop:pq}
For $p\ge1$, the excess $s\ge0$ of this pattern depends only on $p$, and $s>\frac2{\sqrt3}-1$.
\end{proposition}

Let $z_i$ be the horizontal and $y=(1+s)\frac{\sqrt3}2$ the vertical distance from disk $i(q+1)$ of row $q-1$ to disk $i(q+1)$ of row $q$. The contacts give the recurrence
\begin{equation}\label{eq:rec}
  z_0=\frac{1+s}2,\qquad z_{i+1}=2-\sqrt{\frac{4y^2}{z_i^2+y^2}-y^2},
\end{equation}
and the pattern closes, that is, its last disk reaches the right corner, when $z_p=\frac{3-s}2$.

As $m\ge pq$, Theorem~\ref{thm:tight} gives a number $p_0$ such that this pattern is not optimal for any $p\ge p_0$ and any $q\ge1$.

\subsection{\texorpdfstring{The pattern for $T(2k+1)+1$}{The pattern for T(2k+1)+1}}

Here Graham and Lubachevsky propose the ``depressed cage'' pattern for $k\ge5$. We use the contacts in their Figures~5.7 and~5.8, for $n=67$ and $92$: a cage of eleven disks in one corner, whose shape depends only on $s$, and the ripple of the previous subsection with $q=1$ and $k-2$ raised disks. Appendix~\ref{app:cage} lists these contacts.

\begin{proposition}\label{prop:odd}
For every $k\ge3$, a packing of side $2k+s$ with these contacts has $s>\frac2{\sqrt3}-1$.
\end{proposition}

\subsection{Comparison with the new packings}

\begin{lemma}\label{lem:mono}
Let $z_0,\dots,z_p$ satisfy \eqref{eq:rec} for some $s\ge0$. Then $z_0\le z_1\le\dots\le z_p$. For every $s'$ with $0\le s'\le s$, the values $z_0',\dots,z_p'$ defined by \eqref{eq:rec} with $s'$ in place of $s$ exist, and $z_i'\le z_i$ for all $i$.
\end{lemma}

\begin{proof}[Proof of Theorem~\ref{thm:explicit}]
For the chosen family take any row in its half of Table~\ref{tab:layers} covering $k$. Let $m=2k$, $2k+1$ or $3k+1$. As $m\ge M$, the $n$ disks fit with side $m-1+\varepsilon$ by Lemma~\ref{lem:stretch} and Proposition~\ref{prop:cert}.
We show that the pattern of~\cite{GL} has excess greater than $\varepsilon$.

In the last rows of the table $\varepsilon=0.1545<\frac2{\sqrt3}-1$, and this is Proposition~\ref{prop:pq} or~\ref{prop:odd}.
In the other rows let $k_1$ be the largest $k$ of the range. For $n=T(2k)+1$ and $n=T(3k+1)+2$, interval arithmetic gives $z_{k_1}<\frac{3-\varepsilon}2$ at $s=\varepsilon$. By Lemma~\ref{lem:mono}, $z_k<\frac{3-s}2$ for all $k\le k_1$ and $0\le s\le\varepsilon$, so the pattern does not close at any such $s$.
For $n=T(2k+1)+1$, let $D(s)$ be the distance from the cage corner to its last disk on the floor. Closure requires $z_{k-2}=D(s)-\frac72-\frac s2$ (Appendix~\ref{app:cage}). Interval arithmetic gives $z_{k_1-2}<D(s)-\frac72-\frac s2$ for all $s$ in $[0,\varepsilon]$. By Lemma~\ref{lem:mono} the same holds with $z_{k-2}$ for $k\le k_1$, and again the pattern does not close.
\end{proof}

\begin{proposition}\label{prop:single}
Let $n=T(1440)+1=1\,037\,521$. Then $L(n)\le1439.1784368$, while the pattern of~\cite{GL} for this $n$ has side greater than $1439.178437$.
\end{proposition}

The proof is in Appendix~\ref{app:layers}.

\begin{openquestion}
How fast does $L(T(m)+1)-(m-1)$ tend to zero? By Oler's theorem it is at least $\frac1{m+1}$.
What is the least $k$ at which each conjecture fails?
Are the patterns of~\cite{GL} for $n=4T(k)$ and $n=2T(k+1)+2T(k)-1$ always optimal?
\end{openquestion}

\section{Formal verification}\label{sec:verify}

Lean~4 verifies both theorems and all nine supporting lemmas and propositions using only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}, without \texttt{native\_decide} (compiled evaluation). Appendix~\ref{app:layers} points to the files and build instructions.

In \texttt{lean/Challenge.lean}, \texttt{tight} states Theorem~\ref{thm:tight}. For the three families of Theorem~\ref{thm:explicit} in order, \texttt{family\_2k}, \texttt{family\_2k1} and \texttt{family\_3k1} give a feasible side strictly below every side satisfying the stated contacts with $s\ge0$, without assuming that any packing realizes those contacts. In \texttt{lean/Explicit.lean}, \texttt{even\_packing}, \texttt{odd\_packing} and \texttt{two\_packing} derive this nonnegativity from feasibility.

Two steps lie outside Lean. Section~1 converts disks to centers. We also read the contacts of Section~\ref{sec:sides} and Appendix~\ref{app:cage} from the drawings in~\cite[Figures~5.4, 5.7, 5.8 and~5.12]{GL}. To obtain the equations in \texttt{Pattern} and \texttt{CagePattern}, set the squared center distance to $1$ at each marked disk contact. Where two intersections are possible, the drawing specifies the side of the line through the two supporting centers.

\begin{appendices}
\section{\texorpdfstring{Proofs for Sections~\ref{sec:tight}--\ref{sec:sides}}{Proofs for Sections 3 to 5}}\label{app:proofs}

\begin{proof}[Proof of Lemma~\ref{lem:edge}]
Complex conjugation maps $j+r\omega$ to $(j+r)-r\omega$, so it exchanges the two cases. Consider (b), and let $f=-e\ge0$.
Let $g=j+r\omega$ be the difference of a site of $Y$ and a site of $X$. Then $j\ge1$. Let $x=j+\frac r2$ be its real part. As $\eta^2+f^2\ge2\eta$,
\[
  |g-\eta-if|^2-1\ge|g|^2-1-2\eta(x-1)-\sqrt3\,fr .
\]
If $r\le0$ and $x\le1$, the right side is at least $|g|^2-1\ge0$. If $r\le0$ and $x>1$, it is at least $(x-1)(x+1)-2\eta(x-1)\ge0$.
If $r\ge1$, then $x-1\ge\frac r2$ and $|g|^2=x^2+\frac34r^2$, so it is at least
\[
  \tfrac r2\bigl(\tfrac r2+2-2\eta\bigr)+\tfrac34r^2-\sqrt3\,fr=r\,(1-\eta+r-\sqrt3f)>0 .\qedhere
\]
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:chain}]
Let $K=1$ and let $\gamma>0$ be the minimum of $G$. Take a large integer $N$ and $\eta=\frac1{2N}$. Replace the $2N$ sites $0,\dots,2N-1$ by the $2N+1$ points $j-j\eta+iz_j$ with $0\le j\le2N$, where $z_j$ is the low position at $-j\eta$ for even $j$ and the high position for odd $j$ (Figure~\ref{fig:chain}).
As $v$ vanishes at integers, the first point is the site $0$ and the last is the site $2N-1$.
By \eqref{eq:v}, the heights of neighbors differ by at least $\gamma-\eta$, and $(1-\eta)^2+(\gamma-\eta)^2\ge1$ if $N$ is large. Nonconsecutive new points have horizontal separation at least $2(1-\eta)>1$. Unchanged sites of row $0$ are horizontally at least one unit from the chain.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:stretch}]
Let $m=M$. Rows $R+2$ and higher of the lifted lattice are more than $\sqrt3$ above every point of $P$ by (a). With (b), all distances are at least $1$, and there are $T(M)+g$ points.

Let $m=M+t$ with $t\ge1$. Cut $P$ between columns $c+3$ and $c+4$ into a left and a right part. Move the right part by $t$ to the right, and insert the points $(c+i+\frac r2,\frac r2\sqrt3)$ with $4\le i\le t+3$ and $0\le r\le R-1$. The new set $P'$ has $tR$ more points, so its gain for $m$ is again $g$.
Everything in $P'$ lies in the larger triangle: the left wall and the floor are unchanged, and the right wall moves by $t$.

Distances within the left part and within the right part are unchanged. A point on the left and a point on the right had column numbers at least $1$ apart by (c), hence now at least $2$ apart, so \eqref{eq:col} gives distance at least $\sqrt3$.
An inserted point has column number between $c+4$ and $c+t+3$. The points of $P'$ outside the flat columns have column numbers at most $c-1$ or at least $c+t+8$, so they are at least $5$ away in column number, and the flat columns, old and new, belong to one lattice.

It remains to compare $P'$ with rows $r=R,R+1$ of the new lifted lattice, whose points have column numbers $0,\dots,M+t-1-r$.
By \eqref{eq:col}, two points are at distance at least $1$ if their column numbers differ by $2$ or more.
The flat points of row $0$ with $i=0$ and of row $R-1$ with $i=7$ lie in the old triangle, which gives $c\ge0$ and $c+7\le M-R+\varepsilon\le M-R+1$.
\begin{itemize}
\item A point of the left part has column number at most $c+3\le M-R-3$. Lattice points with column number at most $M-1-r$ belong to the old packing, and the others have column number at least $M-R-1$.
\item Move a point of the right part and all lattice points back by $t$. The point returns to its old place, with column number at least $c+4\ge4$. The lattice points with column number at least $0$ belong to the old packing, and the others have column number at most $-1$.
\item Move an inserted point and all lattice points back by the whole number that takes the point to column $c+3$. As $3\le c+3\le M-R-3$, the two arguments above apply together.
\end{itemize}
So all distances are at least $1$, and there are $T(m)+g$ points.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:pq}]
Compare disk $j$ of row $r<q$ with the point $(j+\frac r2,r\frac{\sqrt3}2)$.
Upright triangle $i$ is moved from there by some $(u_i,0)$, and inverted triangle $i$ by some $(w_i,e_i)$.
The left corner gives $u_0=0$. Row $0$ has $m+1$ disks, so the right corner gives $u_p=s-1$.
The contacts between facing disks in each row give
\[
  (1+w_i-u_i)^2+e_i^2=1\qquad\text{and}\qquad(1+u_{i+1}-w_i)^2+e_i^2=1 .
\]
Neighbors are in order from left to right, so $u_{i+1}-w_i=w_i-u_i$.

Row $q$ is moved by $(\frac s2,\frac{\sqrt3}2s)$. So its disk $i(q+1)$ is at height $y=(1+s)\frac{\sqrt3}2$ above row $q-1$, and at horizontal distance $z_i=\frac{1+s}2-u_i$ from disk $i(q+1)$ of that row. The next disk of row $q-1$, at $(1+w_i-u_i,e_i)$ from the latter, has distance $1$ from both and is on the right of the line through them. This gives
\[
  1+w_i-u_i=\frac{z_i}2+\frac12\sqrt{\frac{4y^2}{z_i^2+y^2}-y^2} .
\]
The other contacts of the same two rows give the same equation. As $z_{i+1}=z_i+2-2(1+w_i-u_i)$, we obtain \eqref{eq:rec}, and $u_p=s-1$ means $z_p=\frac{3-s}2$. Nothing here depends on $q$.

Suppose $0\le s\le\frac2{\sqrt3}-1$. Then $\frac{\sqrt3}2\le y\le1$. Let $z^*=1-\sqrt{1-y^2}\le1$. From $(z^*)^2+y^2=2z^*$ and $y^2=z^*(2-z^*)$ we see that $z^*$ is a fixed point of the recursion.
Also $z_0=y/\sqrt3\le z^*$, since this is equivalent to $y\ge\frac{\sqrt3}2$.
For $z_i\ge0$ the right side of the recurrence is nonnegative and increases with $z_i$, so $z_i\le z^*\le1$ for all $i$. But $\frac{3-s}2>1$, so the pattern does not close.

If the pattern closed for two values $s<t$, Lemma~\ref{lem:mono} would give $z_p(s)\le z_p(t)$, but closing means $z_p(s)=\frac{3-s}2>\frac{3-t}2=z_p(t)$. Hence $s$ depends only on $p$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:mono}]
As $z_{i+1}$ exists, $z_i^2+y^2\le4$ and hence $z_i\le2$. The identity
\[
  \bigl((2-z)^2+y^2\bigr)(z^2+y^2)-4y^2=\bigl((z-1)^2+y^2-1\bigr)^2\ge0
\]
gives $2-z_i\ge2-z_{i+1}$.
For the second claim, the right side of \eqref{eq:rec} increases with $z_i\ge0$. In the interior its derivative with respect to $y$ has the sign of $1-4z_i^2/(z_i^2+y^2)^2$, so it does not decrease with $y$ as long as $z_i^2+y^2\ge2z_i$, that is, $(z_i-1)^2+y^2\ge1$.
Let $y'$ belong to $s'$. If $y'\ge1$ then $(z_i'-1)^2+y'^2\ge1$. If $y'<1$, the same holds because $z_i'\le1-\sqrt{1-y'^2}$, as shown in the proof of Proposition~\ref{prop:pq}. It remains true when $y'$ is raised to $y$. At a vanishing radical use continuity. If $z_i'\le z_i$, then $(z_i')^2+(y')^2\le z_i^2+y^2\le4$, so the next radical exists. Thus $z_i'\le z_i$ implies $z_{i+1}'\le z_{i+1}$, and $z_0'\le z_0$.
\end{proof}

\section{\texorpdfstring{The cage in the pattern for $T(2k+1)+1$}{The cage in the pattern for T(2k+1)+1}}\label{app:cage}

Reflect the triangle so that the cage is at the left corner, and let
\[
  C_{r,i}=\Bigl(\tfrac{r+s}2+i,\;(r+s)\tfrac{\sqrt3}2\Bigr)
\]
be the lattice positions, lifted by $s$ rows. The cage consists of eleven disks $A_1,\dots,A_{11}$, held in turn by the following contacts of~\cite[Figures~5.7 and~5.8]{GL}. In Figure~5.7 of~\cite{GL}, our $A_1,\ldots,A_{11}$ are disks $1,2,3,7,4,5,48,11,9,10,22$ in that order. Graham and Lubachevsky~\cite[Section~5]{GL} also report an equivalent packing of the same side with four disks placed differently. Where two positions satisfy a condition, we mean the one in Figure~\ref{fig:cage}.
\begin{itemize}
\item $A_1=(0,0)$ is the corner disk and $A_2=C_{1,0}$. $A_3$ touches $A_1$ and $A_2$. $A_4$ is on the floor and touches $A_3$.
\item $A_5$ touches $A_2$ and $A_4$, so $A_2A_3A_4A_5$ is a rhombus. $A_6$ touches $C_{2,0}$ and $A_5$. $A_7$ touches $C_{3,1}$ and $A_6$. $A_8$ touches $C_{2,3}$ and $A_7$.
\item $A_9$ is on the floor and touches $A_4$. $A_{10}$ touches $A_8$ and $A_9$. $A_{11}$ is on the floor and touches $A_{10}$.
\end{itemize}
Between $A_{11}$ and the other corner the bottom row is the ripple of Section~\ref{sec:pq}, with $k-2$ raised disks. We omit the loose disks of row~$1$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.25,every node/.style={font=\small},xtl/.style={gray!70,fill=gray!15},cor/.style={black,fill=blue!18}]
\clip (-.65,-.55) rectangle (7.6,4.1);
\draw[xtl] (5.751,1.301) circle (.5);
\draw[xtl] (1.251,2.167) circle (.5);
\node at (1.251,2.167) {$C_{2,0}$};
\draw[xtl] (4.251,2.167) circle (.5);
\node at (4.251,2.167) {$C_{2,3}$};
\draw[xtl] (5.251,2.167) circle (.5);
\draw[xtl] (6.251,2.167) circle (.5);
\draw[xtl] (7.251,2.167) circle (.5);
\draw[xtl] (1.751,3.033) circle (.5);
\draw[xtl] (2.751,3.033) circle (.5);
\node at (2.751,3.033) {$C_{3,1}$};
\draw[xtl] (3.751,3.033) circle (.5);
\draw[xtl] (4.751,3.033) circle (.5);
\draw[xtl] (5.751,3.033) circle (.5);
\draw[xtl] (6.751,3.033) circle (.5);
\draw[xtl] (2.251,3.899) circle (.5);
\draw[xtl] (3.251,3.899) circle (.5);
\draw[xtl] (4.251,3.899) circle (.5);
\draw[xtl] (5.251,3.899) circle (.5);
\draw[xtl] (6.251,3.899) circle (.5);
\draw[xtl] (7.251,3.899) circle (.5);
\draw[cor] (0.000,0.000) circle (.5);
\node at (0.000,0.000) {$A_{1}$};
\draw[cor] (0.751,1.301) circle (.5);
\node at (0.751,1.301) {$A_{2}$};
\draw[cor] (0.947,0.320) circle (.5);
\node at (0.947,0.320) {$A_{3}$};
\draw[cor] (1.895,0.000) circle (.5);
\node at (1.895,0.000) {$A_{4}$};
\draw[cor] (1.698,0.981) circle (.5);
\node at (1.698,0.981) {$A_{5}$};
\draw[cor] (2.198,1.847) circle (.5);
\node at (2.198,1.847) {$A_{6}$};
\draw[cor] (3.160,2.120) circle (.5);
\node at (3.160,2.120) {$A_{7}$};
\draw[cor] (3.741,1.306) circle (.5);
\node at (3.741,1.306) {$A_{8}$};
\draw[cor] (2.895,0.000) circle (.5);
\node at (2.895,0.000) {$A_{9}$};
\draw[cor] (3.845,0.312) circle (.5);
\node at (3.845,0.312) {$A_{10}$};
\draw[cor] (4.795,0.000) circle (.5);
\node at (4.795,0.000) {$A_{11}$};
\draw (-1,-.5)--(8,-.5);
\draw (-.866,-.5)--(1.9,4.29);
\end{tikzpicture}
\caption{The corner of the pattern for $T(11)+1=67$ disks, reflected. The disks $A_1,\dots,A_{11}$ (blue) are fixed by contacts with each other, with the floor and with lattice disks (gray). Loose disks of row~$1$ are not drawn.}
\label{fig:cage}
\end{figure}

\begin{proof}[Proof of Proposition~\ref{prop:odd}]
Let the cage be at the left corner, and let $D(s)$ be the distance from this corner to $A_{11}$, the last floor disk of the cage. It does not depend on $k$.
Apply \eqref{eq:rec} from the right corner, with $k-2$ steps. The last floor disk of this ripple is at distance $2(k-2)+\frac{1+s}2-z_{k-2}$ from the right corner. It is also the last floor disk of the cage, at distance $2k+s-D(s)$. So the pattern closes only if
\[
  z_{k-2}=D(s)-\tfrac72-\tfrac s2 .
\]
Suppose $0\le s\le\frac2{\sqrt3}-1$. Then $z_{k-2}\le1$, as shown in the proof of Proposition~\ref{prop:pq}. But interval arithmetic on the explicit formula for $D$ gives $D(s)-\frac72-\frac s2>1.37$ for all $s$ in $[0,0.1548]$.
\end{proof}

The formulas of Section~\ref{sec:sides} reproduce all digits printed in~\cite{GL} for $1/(m-1+s)$ at $n=29$, $30$, $37$, $46$, $56$, $57$, $79$, $93$ and $254$. For $n=29$ and $46$ these are the values of the packings t29b63.2 and t46b106.2, which Graham and Lubachevsky rank second. They rank the depressed cage first at $n=67$, $92$ and $121$. At $n=67$, $92$, $106$ and $121$ the formulas differ from the printed values by less than $3\cdot10^{-16}$.

\section{The layers, the checks and the smaller example}\label{app:layers}

The layers of Table~\ref{tab:layers} are built as follows.
At each end stand pairs of an upright and an inverted triangle $T(R)$.
Suppose that an upright triangle stands $u$ to the left of its lattice position. The next inverted triangle stands $u+a$ to the left of its position and is raised by $e$, and the next upright one stands $u+2a$ to the left, on the floor.
The ideal step has $(1-a)^2+e^2=1$, with $e$ the largest height that the lifted lattice allows at offset $u+a$. The programs then make $e$ and $a$ smaller by about $10^{-10}$ and round to multiples of $10^{-12}$, so that $(1-a)^2+e^2$ is slightly more than $1$.
In the two layers with $\varepsilon=0.1545$, the steps of the last pair are shortened further, so that the triangles end at a prescribed offset. There $(1-a)^2+e^2$ exceeds $1$ by up to $2\cdot10^{-5}$.
The program \texttt{make\_layer.py} writes these two layers and \texttt{make\_piece.py} the others, from the data in \texttt{layers.txt}.
The right end is built in the same way from the right corner. Between the two ends the rows are flat, except for a core in which $R-1$ points are missing for gain $1$ and $R-2$ for gain $2$.
Most of the cores are chains as in Section~\ref{sec:tight}. All were found by a computer search.

The search uses floating-point arithmetic to choose the points of Proposition~\ref{prop:cert}. The checker uses the rounded integer coordinates to test the walls, conditions (a) to (c), the gain and every distance that could be less than~$1$ exactly. It also compares Table~\ref{tab:layers} with the layer records.
The bounds in Section~\ref{sec:sides} use interval arithmetic with $60$ digits.

In the \href{https://github.com/6/clank-lab/tree/triangle-packing-families-v4/results/triangle-packing-families}{accompanying files}, \texttt{checks/check\_all.py} checks the layers, the scaled example and the interval bounds. See \texttt{lean/README.md} for build instructions and axiom output.
For Proposition~\ref{prop:single}, Lean checks the unscaled bottom layer and proves that the remaining rows fit at side $1439.17843527$. The script independently checks the scaled copy below, whose side rounds up to $1439.1784368$.

\begin{proof}[Proof of Proposition~\ref{prop:single}]
The packing has nine rippled rows under a lattice lifted by $0.17843527$ rows, with $70$ pairs of triangles $T(9)$ at each end and a middle part found by a computer search. The check uses a copy scaled up by the factor $1+10^{-9}$, with coordinates rounded to multiples of $10^{-12}$. The script checks all distances and wall constraints exactly.
For the pattern, interval arithmetic gives $z_{720}<\frac{3-s}2$ at $s=0.178437$, and Lemma~\ref{lem:mono} covers all smaller $s$.
\end{proof}
\end{appendices}


\begin{thebibliography}{99}
\small
\setlength{\itemsep}{1pt}
\raggedright
\bibitem{Amore} P. Amore, Circle packing in regular polygons, \emph{Phys. Fluids} \textbf{35} (2023), 027130.
\bibitem{AmoreC} P. Amore, Coordinates of the packing configurations of arXiv:2212.12287, data set, Zenodo, 2023, \url{https://doi.org/10.5281/zenodo.7574070}.
\bibitem{CG} F. Chung and R. L. Graham, Packing equal squares into a large square, \emph{J. Combin. Theory Ser. A} \textbf{116} (2009), 1167--1175, \url{https://doi.org/10.1016/j.jcta.2009.02.005}.
\bibitem{Furedi} Z. F\"uredi, The densest packing of equal circles into a parallel strip, \emph{Discrete Comput. Geom.} \textbf{6} (1991), 95--106.
\bibitem{GL} R. L. Graham and B. D. Lubachevsky, Dense packings of equal disks in an equilateral triangle: from 22 to 34 and beyond, \emph{Electron. J. Combin.} \textbf{2} (1995), \#A1.
\bibitem{H1} J. Hernandez, The densest packings of 22 to 26 equal circles in an equilateral triangle, preprint, Zenodo, December 2026, \url{https://doi.org/10.5281/zenodo.25694954}. Joint work with an AI system.
\bibitem{H2} J. Hernandez, The densest packings of 29, 30 and 31 equal circles in an equilateral triangle, preprint, Zenodo, December 2026, \url{https://doi.org/10.5281/zenodo.25701052}. Joint work with an AI system.
\bibitem{M1} J. B. M. Melissen, Densest packings of congruent circles in an equilateral triangle, \emph{Amer. Math. Monthly} \textbf{100} (1993), 916--925.
\bibitem{M2} J. B. M. Melissen, Optimal packings of eleven equal circles in an equilateral triangle, \emph{Acta Math. Hungar.} \textbf{65} (1994), 389--393.
\bibitem{MS} J. B. M. Melissen and P. C. Schuur, Packing 16, 17 or 18 circles in an equilateral triangle, \emph{Discrete Math.} \textbf{145} (1995), 333--342.
\bibitem{MJ} Moki and Julio, 16 equal circles in an equilateral triangle: a computer-assisted proof of optimality, GitHub, September 2026, \url{https://github.com/Hashirama1337s/moki-julio-circle-packing/tree/v2.7/proofs/triangle16}.
\bibitem{Oler} N. Oler, A finite packing problem, \emph{Canad. Math. Bull.} \textbf{4} (1961), 153--155.
\bibitem{Se} seshat1789, Leaps in Bounds, folders \texttt{circle-in-equilateral-16}, \texttt{-17} and \texttt{-22}, GitHub, December 2026, \url{https://github.com/seshat1789/leaps-in-bounds/tree/a555521cea9d99b2f292b0d30cf6640f100028ac/research}.
\end{thebibliography}
\end{document}